\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{mathtools}
\usepackage{url}

\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-6>eufm5<6-8>eufm7<8->eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-6>eufb5<6-8>eufb7<8->eufb10}{}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[2]
\title[Weak mixing in convex polytopes]{Weak Mixing of Billiards in Convex Polytopes}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\date{December 22, 2026}
\thanks{The argument follows OpenAI's work on triangular billiards. The author prepared this account with GPT-6.3. See the AI statement on page~\pageref{B:AI}.}
\usepackage[unicode,bookmarksnumbered=true,bookmarksdepth=3,hidelinks]{hyperref}
\hypersetup{pdftitle={Weak Mixing of Billiards in Convex Polytopes},pdfauthor={Xiyu Hu}}
\begin{document}
\begin{abstract}
This paper explores how OpenAI's proofs of ergodicity and weak mixing
for triangular billiards with an irrational angle apply to billiards
in higher-dimensional convex polytopes. The author claims no
essentially new idea or method of proof.

Let $H$ be the group generated by the linear facet reflections of a
bounded convex polytope with nonempty interior in $\mathbb R^d$,
$d\ge3$. For normalized Liouville measure, the full unit-speed
billiard flow is weakly mixing if and only if $H$ is infinite and
irreducible. The same criterion characterizes ergodicity. The time
eigenspaces satisfy
\[
 \mathcal E_\lambda=\{0\}\quad(\lambda\ne0),\qquad
 \mathcal E_0\simeq L^2(S^{d-1},\sigma)^{\overline H}.
\]
In each fixed dimension $d\ge3$, all but finitely many similarity
classes of simplices have weakly mixing billiard flow. Examples
include every regular simplex, in particular the regular tetrahedron,
and some tetrahedra with all dihedral angles rational multiples of $\pi$.

The planar proof uses a single angular Fourier index. In higher
dimensions one can retain this index by rotating the velocity
together with an auxiliary perpendicular unit vector. The orbit
cutoff and the cancellation of interior Fourier modes then apply
on the space of frames. Averaging over the auxiliary vector recovers
the full spatial gradient of the physical eigenfunction.
\end{abstract}
\maketitle
{\small\tableofcontents}
\newpage
\section{Introduction}\label{B:intro}

This exploratory account applies OpenAI's triangle arguments
\cite{OpenAIE,OpenAIWM} to motion inside a solid. In the author's
view, the passage to higher dimensions presents no obstacle that
calls for a fundamentally new idea. We explain how the orbit cutoff
and angular cancellation of those papers work on a space of frames.

Consider a particle moving freely inside a regular tetrahedron. It reflects
elastically whenever it meets a face. Does a typical orbit sample the
volume of the tetrahedron and the sphere of directions uniformly?
If two noninteracting particles start independently, do their
simultaneous observations sample the product measure?

Here the particle moves inside the solid. On its surface, three
equilateral triangles meet at each vertex, giving cone angle $\pi$.
In the solid it is the angle between reflecting planes that matters.
The interior dihedral angle is $\arccos(1/3)$. At the collision in
Figure~\ref{B:tetrafig} the tangential velocity is preserved and the
component along the outward normal $n_i$ changes sign.

% Orthographic view of a regular tetrahedron and a specular segment.
% Base vertices (+/-1,-1/sqrt(3),0),(0,2/sqrt(3),0), apex (0,0,sqrt(8/3)).
% The two interior points (+/-.4,-.15,.52) reflect through (0,-.15,0).
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,line cap=round,line join=round,inner sep=1.3pt,
 font=\small,ray/.style={line width=1.1pt},
 direction/.style={ray,-{Stealth[length=5.7pt,width=4.9pt]}},
 edge/.style={line width=.7pt},hidden/.style={dash pattern=on 2.8pt off 2.6pt,line width=.5pt}]
 \coordinate (A) at (3.16,5.28);
 \coordinate (B) at (125.27,14.04);
 \coordinate (C) at (45.57,52.68);
 \coordinate (D) at (58,116.49);
 \coordinate (q) at (59.61,20.27);
 \coordinate (x) at (35.19,47.98);
 \coordinate (y) at (84.04,51.48);
 \draw[edge] (A)--(D)--(B)--cycle;
 \draw[hidden] (A)--(C)--(B) (C)--(D);
 \draw[ray] (x)--(q)--(y);
 \draw[direction] (x)--(49.84,31.35);
 \draw[direction] (q)--(75.49,40.56);
 \fill (q) circle[radius=1.85pt] (x) circle[radius=1.3pt] (y) circle[radius=1.3pt];
 \node[above] at (33,50) {$x$};
 \node[above] at (85,53) {$y$};
 \draw[line width=.46pt] (61,19)--(82,1)--(92,1);
 \node[right] at (93,1) {$q$};
 \node at (63,-16) {(a) Interior flight};
 \begin{scope}[shift={(227,0)}]
   \draw[edge] (-62,38)--(62,38);
   \node[above left] at (62,40) {$F_i$};
   \draw[hidden] (0,38)--(0,107);
   \draw[line width=.65pt,-{Stealth[length=5pt,width=4pt]}] (0,38)--(0,4);
   \node[right] at (2,9) {$n_i$};
   \draw[ray] (-48,100.4)--(0,38)--(48,100.4);
   \draw[direction] (-48,100.4)--(-20,64);
   \draw[direction] (0,38)--(30,77);
   \draw[line width=.54pt] (0,38) ++(52.43:19pt)
      arc[start angle=52.43,end angle=127.57,radius=19pt];
   \node at (-10.5,69) {$\theta$};
   \node at (10.5,69) {$\theta$};
   \node at (-44,77) {$v$};
   \node at (47,77) {$S_i v$};
   \fill (0,38) circle[radius=1.85pt];
   \node[below left] at (-2,36) {$q$};
   \node at (0,-16) {(b) Normal section};
 \end{scope}
 \begin{scope}[shift={(391,0)}]
   \draw[edge] (-62,56)--(62,56);
   \draw[ray] (-41,109.3)--(41,2.7);
   \draw[direction] (-41,109.3)--(-18,79.4);
   \draw[direction] (0,56)--(26,22.2);
   \fill (0,56) circle[radius=1.85pt];
   \node[above right] at (2,58) {$q$};
   \node at (33,91) {$\Omega_+$};
   \node at (-33,21) {$\Omega_-$};
   \node at (0,-16) {(c) Flat chart on the double};
 \end{scope}
\end{tikzpicture}
\caption{A collision at a facet. The two segments lie in the solid.
In the plane containing the incoming velocity and the normal,
reflection gives equal angles. Reflecting the second sheet across
the facet turns the broken path into a straight line.}
\label{B:tetrafig}
\end{figure}

Hasselblatt and Katok \cite[Section~8.5(h)]{HK} singled out the
regular tetrahedron when explaining the difficulty of extending the
planar theory to polyhedra. Berger \cite[Section~1.9.3, p.~112]{Berger}
asked whether its billiard dynamics is ergodic. Even the high symmetry
of the table leaves room for quite different kinds of orbits.
B\'edaride and Rao \cite{BR} constructed periodic trajectories of
periods $d+1$ and $2d$ in a regular $d$-simplex. In a tetrahedron
these give four and six collisions per period. The questions above
concern almost every initial condition for volume times spherical
measure.

The criterion below answers both questions affirmatively for the
regular tetrahedron. It depends only on the directions of the facet
normals, regardless of the facet offsets.

In the plane, reflections in the sides of an irrational angle
generate a dense group of rotations and reflections. In space the
product of two reflections can fix an axis. In a right prism over
an irrational triangle, for instance, the absolute vertical speed
is conserved. The criterion must detect such a splitting.

\newpage
\pdfbookmark[2]{The spectral criterion}{spectrumstatement}
\noindent\textbf{The spectral criterion.}
Let $\Omega\subset\mathbb R^d$, $d\ge3$, be a bounded closed convex
polytope with nonempty interior. If $n_i$ is the outward unit normal
of the facet $F_i$, put
\[
 S_i v=v-2\langle v,n_i\rangle n_i,\qquad
 H=\langle S_1,\ldots,S_q\rangle,\qquad K=\overline H\subset O(d).
\]
Thus $S_i$ is the linear action on velocities. Form a graph $\Gamma$
on the facets by joining $i\ne j$ whenever $\langle n_i,n_j\rangle\ne0$.
This rule tests \emph{all} pairs of facets, even disjoint ones.
Write $\sigma$ for spherical probability and set
\[
 Z=\Omega^\circ\times S^{d-1},\qquad
 d\mu(x,v)=|\Omega|^{-1}\,dx\,d\sigma(v).
\]
The unit-speed billiard flow $\Phi_t$ acts modulo null sets
(Section~\ref{B:double}). For its Koopman group $U_tf=f\circ\Phi_t$
on complex $L^2(Z,\mu)$ let
\[
 \mathcal E_\lambda=\{f:U_tf=e^{i\lambda t}f
                \text{ for all }t\in\mathbb R\},\qquad\lambda\in\mathbb R.
\]

\begin{theorem}[Point spectrum and weak mixing]\label{B:main}
For the full billiard flow in $\Omega$,
\begin{equation}\label{B:specformula}
 \mathcal E_\lambda=\{0\}\quad(\lambda\ne0),\qquad
 \mathcal E_0=\{(x,v)\mapsto a(v):a\in L^2(S^{d-1},\sigma)^K\}.
\end{equation}
The following conditions are equivalent.
\begin{enumerate}
 \item The flow is weakly mixing, i.e., its product with itself is ergodic.
 \item The flow is ergodic.
 \item $K$ acts transitively on $S^{d-1}$.
 \item $K=O(d)$.
 \item $H$ is infinite and $\Gamma$ is connected.
\end{enumerate}
\end{theorem}

Connectedness here is equivalent to irreducibility of $H$ on
$\mathbb R^d$. The passage from (5) to (4) is the reflection theorem
of Eaton and Perlman \cite[Theorem~1]{EatonPerlman}.
The dynamical issue lies in \eqref{B:specformula}. A word in $H$
specifies a formal succession of collisions. It need not be the
itinerary of any orbit. Density of $H$ therefore cannot by itself
rule out an invariant depending jointly on position and direction.

\begin{corollary}[Simplices]\label{B:simplex}
For each fixed $d\ge3$, all but finitely many similarity classes
of $d$-simplices have weakly mixing billiard flow. This holds for
every simplex with an irrational dihedral angle relative to $\pi$,
in particular for every regular $d$-simplex.
\end{corollary}

For the regular tetrahedron the answer to both opening questions
is therefore affirmative. More explicitly, fix measurable sets
$A,B\subset Z$. For almost every pair $(z,z')$ with respect to
$\mu\times\mu$, the ergodic theorem gives
\[
 \lim_{T\to\infty}\frac1T\int_0^T
   \mathbf1_A(\Phi_tz)\,\mathbf1_B(\Phi_tz')\,dt=\mu(A)\mu(B).
\]
Taking $B=Z$ recovers the single-particle assertion. Taking
$A=B$ shows that the two particles spend a fraction $\mu(A)^2$
of their time together in $A$.

Section~\ref{B:tests} gives a finite test on the normals and proves
the corollary. It also gives a weakly mixing tetrahedron with all
dihedral angles in $\pi\mathbb Q$. Section~\ref{B:piston} applies the
criterion to a finite gas separated by a movable piston. Chernov,
Lebowitz and Sinai \cite[p.~1114]{CLS} suggested ergodicity for
typical piston masses. In the one-dimensional model with at least
one particle on each side and all gas particles of unit mass, the
only exceptional piston mass is one.

All statements concern the continuous-time flow at fixed positive
speed. Strong mixing lies outside the scope of this paper.

\newpage
\subsection{Proof overview}\label{B:overview}
\emph{Where does the circle go?}
In the plane, rational approximation plays a central role in
generic ergodicity \cite{KMS} and in explicit ergodic examples
\cite{Vorobets}. Chaika and Forni \cite{ChaikaForni} proved generic
weak mixing by studying pairs of directions on translation surfaces.
A different route starts with a single table. On a flat surface the
velocity has one angular variable. One can study horizontal derivatives
through its Fourier modes, as in the cohomological theory of Forni
and Moll \cite{ForniMoll}. OpenAI's proofs for triangles
\cite{OpenAIE,OpenAIWM} use long averages along orbit segments
that stay clear of the vertices. Cancellation among angular Fourier
modes then reduces the estimate to the end of a Fourier tail.
The accounts in \cite{Hu,Polygon} recast these arguments using two
spatial smoothing scales, first for invariant functions and then for
the eigenfunction equation. We follow that exposition here.

For $d\ge3$ the velocity sphere has dimension at least two. A Fourier
series on a fixed great circle would examine a null set of velocities.
Moreover, the next reflection generally changes the plane of that
circle. We keep the choice of plane as a variable.

Double $\Omega$ across its facets. Adjoin to $v$ a unit vector
$w\perp v$ and transport the pair in parallel. In physical coordinates
both vectors reflect at a collision. In a flat chart we may rotate
the pair through $\alpha$ by
\[
 (v,w)\longmapsto(v\cos\alpha+w\sin\alpha,
                    -v\sin\alpha+w\cos\alpha).
\]
This right circle action commutes with every change of flat chart,
including a reflection. It supplies the same integer index in every
dimension.

% A right rotation of the marked plane, and the conditional sphere in d=3.
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,inner sep=1.3pt,font=\small,
 line cap=round,line join=round,
 axis/.style={line width=.94pt,-{Stealth[length=5.3pt,width=4.5pt]}},
 rot/.style={axis,dash pattern=on 3pt off 1.9pt},
 thinarr/.style={line width=.53pt,-{Stealth[length=4pt,width=3pt]}}]
 \begin{scope}[shift={(99,66)}]
  \draw[line width=.46pt] (0,0) circle[radius=50pt];
  \draw[axis] (0,0)--(50,0) node[right] {$v$};
  \draw[axis] (0,0)--(0,50) node[above] {$w$};
  \draw[rot] (0,0)--(34:50pt) node[above right] {$v_\alpha$};
  \draw[rot] (0,0)--(124:50pt) node[above left] {$w_\alpha$};
  \draw[thinarr] (22,0) arc[start angle=0,end angle=34,radius=22pt];
  \draw[thinarr] (0,22) arc[start angle=90,end angle=124,radius=22pt];
  \node at (17:32pt) {$\alpha$};
  \node at (107:32pt) {$\alpha$};
  \fill (0,0) circle[radius=1.55pt];
  \node[below left] at (-1,-2) {$x$};
  \node at (0,-68) {(a) Fix the oriented plane};
 \end{scope}
 \begin{scope}[shift={(336,56)}]
  \draw[line width=.48pt] (0,0) circle[radius=48pt];
  \draw[line width=.59pt,dash pattern=on 2.7pt off 2.4pt] (-48,0)
    arc[start angle=180,end angle=0,x radius=48pt,y radius=15pt];
  \draw[line width=.85pt] (-48,0) arc[start angle=180,end angle=360,x radius=48pt,y radius=15pt];
  \draw[line width=.43pt,dash pattern=on 1pt off 1.7pt] (0,-48)--(0,0);
  \draw[axis] (0,0)--(0,45.60);
  \node[above] at (0,49.2) {$v$};
  \draw[axis] (0,0)--(39.32,-8.60);
  \node at (55,-14) {$w$};
  \draw[rot] (0,0)--(-27.53,-12.29) node[below left] {$w'$};
  \draw[line width=.5pt] (0,7)--(6.6,5.56)--(6.6,-1.44);
  \fill (0,0) circle[radius=1.55pt];
  \draw[line width=.45pt] (26,12.6)--(54,30)--(60,30);
  \node[right] at (61,30) {$S(v^\perp)$};
  \node at (0,-58) {(b) Fix the velocity};
 \end{scope}
\end{tikzpicture}
\caption{Two different averages. In (a) both vectors rotate in their
plane, giving the Fourier index $j\in\mathbb Z$. In (b) the velocity
stays fixed while the auxiliary vector ranges over the unit sphere
in $v^\perp$, drawn for $d=3$.}
\label{B:framefig}
\end{figure}

The cost of introducing $w$ is that the two derivatives
$X=v\cdot\nabla_x$ and $Y=w\cdot\nabla_x$ see only a plane.
For a function $F$ lifted from the physical billiard, however,
$F(x,v)$ is independent of $w$. Conditional averaging gives
\[
 \mathbb E[ww^{\mathsf T}\mid v]=\frac{I-vv^{\mathsf T}}{d-1},
 \qquad
 \nabla_xF=vXF+(d-1)\mathbb E[wYF\mid x,v].
\]
Thus it suffices to recover one transverse derivative on the entire
frame bundle. We use independence of $w$ only after undoing the
Fourier decomposition. The individual modes need not have it.

\newpage
\pdfbookmark[3]{Two scales and one angular lattice}{angularstrategy}
\noindent\emph{From one derivative to two.}
For a lifted eigenfunction $F\in L^2$, moving the flow to a smooth
compactly supported test function and differentiating gives
$DF=0$ in distributions, where $D=X-i\lambda$. This says nothing
directly about $YF$. The test we want to use,
$A_mF=-i\Pi_{\ge m+1}YF$, involves precisely the missing derivative.

Following OpenAI \cite[Section~5]{OpenAIE} and
\cite[Section~4]{OpenAIWM}, discard trajectories that come within
$L\varepsilon$ of the singular set during $[0,T]$. Here that set is
the codimension-two skeleton, so its $\varepsilon$-neighborhood costs $O(\varepsilon^2)$
in volume. At unit speed a mesh of spacing $\varepsilon$ suffices,
with a slightly enlarged neighborhood. Thus the discarded measure is
$O(\varepsilon^2+T\varepsilon)$. Fix a small $s>0$ and take
$T=s/\varepsilon$. Average the retained part with the compensating
phase and smooth the resulting $g_\varepsilon$ in all $d$ spatial
variables. For $u^\varepsilon=S_\varepsilon g_\varepsilon$ we obtain
\[
 \|Du^\varepsilon\|_2\lesssim_{s,F}\varepsilon,\qquad
 \|\nabla_xu^\varepsilon\|_2\lesssim_F\varepsilon^{-1}.
\]
Only the two endpoints of the average contribute to the first
bound. The factor $1/T=\varepsilon/s$ exactly compensates the
derivative loss in the second. The product is bounded, and we need
it to vanish in the pairing.

\smallskip
\noindent\emph{What survives the cutoff.}
The operators $P=(X-iY)/2$ and $Q=(X+iY)/2$ raise and lower
the circle index. In mode $j+1$, $Xu$ gives $Pu_j+Qu_{j+2}$
and $-iYu$ gives $Pu_j-Qu_{j+2}$. In the real pairing the cross
terms cancel. Flatness gives $\|Pu_j\|_2=\|Qu_j\|_2$, so summing
from $j=m$ leaves two adjacent energies. The terms containing
$\lambda$ telescope with a shift of one. These two shifts explain
why OpenAI sums over consecutive modes \cite[Section~3]{OpenAIWM}.

At one radius this calculation bounds each mode. As in
\cite{Polygon}, polarize at $\varepsilon\ll\delta$ to obtain equality
in the limit. One error is
$O_{s,F}(\varepsilon/\delta)$. In the other pairing the derivative
falls on the finer input, giving only
$O_{s,F}(\delta/\varepsilon)$. Here we \emph{move the coarser
convolution before taking either limit}. By symmetry of the radial
kernel and commutation of $A_m$ with local spatial convolution,
\[
 \langle A_m u^\varepsilon,Du^\delta\rangle
   =\langle A_m S_\delta u^\varepsilon,Dg_\delta\rangle_{W_\delta}.
\]
Here $W_\delta$ is the safe region at scale $\delta$.
First let $\varepsilon\downarrow0$ at fixed $\delta$. The weak
limit $u$ is now a fixed input, so $\delta\nabla_xS_\delta u$
tends to zero in the regular region as $\delta\downarrow0$.

\smallskip
\noindent\emph{Rigidity on the integer line.}
Write $a_j^2=\|Xu_j\|_2^2+\|Yu_j\|_2^2$. The resulting identity is
\[
 a_m^2+a_{m+1}^2
   =4\operatorname{Re}\langle i\lambda u_{m+1},Pu_m\rangle.
\]
Completing the square bounds each energy. Substituting the
transport equation relates neighboring modes. We obtain, respectively,
\[
 a_j\le|\lambda|\,\|u_j\|_2,\qquad a_j^2\le a_{j-1}a_{j+1}.
\]
The first inequality gives decay at both ends by Parseval. The
second forces a positive maximum to propagate along $\mathbb Z$.
Thus $Xu=Yu=0$. Only now do we let $s\downarrow0$
to recover $F$. Averaging over $w$ as in Figure~\ref{B:framefig}(b)
now eliminates all spatial dependence. Comparing the two sides of
each unfolded facet leaves exactly the $H$-invariant functions of
velocity at frequency zero.

\begin{center}
  \textbf{Lean formalization of this paper}\\[2pt]
  \href{https://github.com/hxypqr/billiards-lean4}{%
    \textcolor[HTML]{7030A0}{\textnormal{https://github.com/hxypqr/billiards-lean4}}}
\end{center}

\subsection*{AI statement}\label{B:AI}
In the discussions with GPT-6.3 that led to \cite{Polygon}, the author
asked how OpenAI's triangle arguments \cite{OpenAIE,OpenAIWM} would
work inside a higher-dimensional polytope. GPT-6.3 drafted the
argument in this setting. The author worked through the proof,
reorganized the exposition and dictated successive revisions.

\newpage
\section{The metric double and the flow}\label{B:double}

Identify corresponding boundary points of two copies of $\Omega$,
and denote the resulting compact length space by $M$. Use the path
metric induced by Euclidean length on each copy. Let $\Sigma$ be the
image of the union of all faces of codimension at least two.
The regular part $M_0=M\setminus\Sigma$ is a connected flat manifold
without boundary. In a chart crossing the relative interior of a facet,
reflect the second copy across its supporting hyperplane. The changes
of coordinates are Euclidean isometries on connected overlaps.
This is the metric double construction used in polyhedral billiards,
as in \cite{Polyhedral}. Write $p:M\to\Omega$ for folding and
$r(x)=d_M(x,\Sigma)$.

\begin{lemma}\label{B:geometry}
There are constants $c,C>0$ depending only on the polytope such that
\[
 \operatorname{vol}\{r<h\}\leq Ch^2
\]
for all sufficiently small $h>0$. For every $x\in M_0$ the metric
ball $B_M(x,cr(x))$ is isometric to a Euclidean ball of the same
radius. Parallel translation in this ball is ordinary translation
in its flat coordinates.
\end{lemma}

\begin{proof}
Folding is length nonincreasing. Conversely, the Euclidean segment
from $p(x)$ to a nearest point of the skeleton lies in $\Omega$.
Using this segment on the sheet of $x$ shows that $r(x)$ equals the
Euclidean distance to the skeleton. Each bounded face of codimension
at least two has an $h$-neighborhood of volume $O(h^2)$, by projection
onto its affine span and the complementary normal space. Sum over the
finitely many faces on both sheets.

Let $\ell_i$ be signed distance to the supporting hyperplane of $F_i$,
positive on $\Omega^\circ$. For $i\ne j$, let $b_{ij}>0$ be the
minimum of $\ell_i(a)+\ell_j(a)$ over vertices $a$ outside
$F_i\cap F_j$. In any convex representation of $p(x)$ by vertices,
the total weight of those outside $F_i\cap F_j$ is at most
\[
 \frac{\ell_i(p(x))+\ell_j(p(x))}{b_{ij}}.
\]
If the intersection is nonempty, move this weight to any common
vertex. The resulting point is in the skeleton. If the intersection
is empty, the displayed number is at least one. In either case
\[
 \ell_i(p(x))+\ell_j(p(x))
 \geq \frac{b_{ij}}{\operatorname{diam}(\Omega)}\,r(x).
\]
Choose $0<c<1/20$ so small that $20c$ is less than the smallest
coefficient on the right. At most one supporting hyperplane meets
the Euclidean ball of radius $10cr(x)$ about $p(x)$.

Any path of length less than $10cr(x)$ starting from $x$ folds into
this ball and can therefore encounter only one kind of facet. If
necessary, unfold the second sheet across that facet. The two sheets
then occupy opposite half-spaces and agree precisely on the seam,
so this chart is injective. All points of
the Euclidean ball are realized in the unfolded chart. Indeed,
folding a point across the one hyperplane toward the half-space of
the center cannot increase its distance to the center, and the other
half-space constraints hold throughout the ball. Segments from the
center give paths of the same length in the double. For two points
in the concentric ball of radius $cr(x)$, any shortcut would have
length less than $2cr(x)$ and would stay within distance $3cr(x)$
of $x$. It too lies in the unfolded chart. This proves the metric
assertion, including for centers on the open gluing facet.
\end{proof}

Let $\mathcal V$ be the bundle over $M_0$ of ordered orthonormal
two-frames $(v,w)$. Endow it with probability $\nu$ given by
normalized volume on the base, uniform $v$ on the unit sphere,
and uniform $w$ on the unit sphere of $v^\perp$ conditional on $v$.
This is the invariant probability on the Stiefel fibers. The local
flow $\Psi_t$ travels along $v$ with both $v$ and $w$ parallel.

\begin{lemma}\label{B:flow}
The frame flow has an invariant conull set on which it is defined
for all positive and negative times and preserves $\nu$. Outside a
further invariant null set, each compact orbit segment crosses
only finitely many gluing facets, all transversely. The same
statements hold upon forgetting $w$.
\end{lemma}

\begin{proof}
For fixed $t$, first consider only the domain of survival between
times $0$ and $t$. Every surviving orbit segment is compactly
contained in the regular part. Finitely many charts give a local
description by $(x,v,w)\mapsto(x+\tau v,v,w)$ and simultaneous
isometries of base and frame. These preserve the local product
measure. The reverse flow provides the inverse. A countable cover
of the survival domain and injectivity give measure preservation
on that domain.

Suppose an orbit fails to extend forward by some time $T$. Its base
has a limit in $M$ at the terminal time, by unit speed. This limit
must be in $\Sigma$, since in a regular chart the orbit would
extend. On a grid of step $h$, the last grid time strictly before
the terminal time is a survival time at which $r\le h$. Time zero
is included. By the preceding paragraph and Lemma~\ref{B:geometry},
the initial set in question has measure at most
$C(1+T/h)h^2$. Let $h$ tend to zero. Reverse time and take a countable
union over positive integer $T$. The resulting set of complete
orbits is invariant.

On a compact regular orbit segment we have $r\ge\delta>0$.
Subdivide a segment of length $T$ into $O_\Omega(1+T/\delta)$
subsegments, each contained in a chart of the preceding lemma
meeting at most one gluing facet. Tangency at a point of an open
facet implies an interval of motion within the facet. Those
trajectories meet a facet at a rational time and hence form an
invariant null set, by the countable union bound on the event of
such an interval. Each remaining subsegment crosses the facet at
most once. The proof applies with or without $w$.
\end{proof}

\begin{lemma}\label{B:lift}
On $L^2(\mathcal V,\nu)$ the operators
$\mathcal U_t h=h\circ\Psi_t$ form a strongly continuous unitary
group. There is an isometry $J:L^2(Z,\mu)\to L^2(\mathcal V,\nu)$
such that $\mathcal U_tJ=JU_t$ for every $t$.
\end{lemma}

\begin{proof}
First apply dominated convergence at $t=0$ to compactly supported
continuous functions. Then use density, measure preservation and
the group law. The map $\pi$ forgetting $w$ and taking base and
velocity to physical coordinates on either sheet satisfies
$\pi_*\nu=\mu$. Both initial sheets give the same
physical evolution. In a chart crossing $F_i$, the velocity in
physical coordinates on the other sheet is changed by $S_i$.
Lemma~\ref{B:flow} gives finitely many such steps on each compact
time interval. States on a facet at either endpoint of the interval
are null for each fixed time. Hence folding realizes the physical
flow modulo null sets, and $Jf=f\circ\pi$ has the asserted properties.
All equalities here are $L^2$ equalities, so no simultaneous choice
of pointwise values at all collision times is needed.
\end{proof}

\section{The right circle action and a bilinear identity}

In flat coordinates set
\[
 X=v\cdot\nabla_x,\qquad Y=w\cdot\nabla_x,\qquad
 P=\tfrac12(X-iY),\qquad Q=\tfrac12(X+iY).
\]
Here $\nabla_x$ holds the frame parallel. Since chart changes act
simultaneously on the base and frame, these operators are intrinsic.
Inner products are linear in the first slot.
Let $\nabla_2 h=(Xh,Yh)$ and define $\mathcal D_0$ to be the graph
closure of $C_c^\infty(\mathcal V)$ for the norm
$(\|h\|_2^2+\|\nabla_2 h\|_2^2)^{1/2}$.

The right circle action and its Fourier projections are
\begin{align*}
 R_\alpha(v,w)&=(v\cos\alpha+w\sin\alpha,-v\sin\alpha+w\cos\alpha),\\
 T_\alpha h(x,v,w)&=h(x,R_\alpha(v,w)),\\
 h_j=\Pi_j h&=\frac1{2\pi}\int_0^{2\pi}e^{-ij\alpha}T_\alpha h\,d\alpha,
 \qquad j\in\mathbb Z .
\end{align*}
The right action commutes with left orthogonal changes of coordinates
and preserves the fiber measure. Each $h_j$ is a function on the
entire frame bundle. The choice of two-plane remains a variable.
We take these projections on the full regular bundle. The set of
frames whose trajectories avoid the skeleton for a prescribed
time need not be invariant under $R_\alpha$.

Writing $Vh=\left.\frac{d}{d\alpha}T_\alpha h\right|_{\alpha=0}$
on the smooth core, we recover the Lie algebra of the planar
Euclidean motion group $\mathrm{SE}(2)$,
\[
 [V,X]=Y,\qquad [V,Y]=-X,\qquad [X,Y]=0.
\]
The first two identities follow by differentiating the two frame
vectors. The third uses parallel coordinates. This calculation is
local and works in every dimension. The next lemma identifies a
domain on which its integrated consequences hold without boundary
terms at the singular set.

\begin{lemma}\label{B:graph}
The graph of $\mathcal D_0$ is a weakly closed subspace of three
copies of $L^2$. On this domain one has
\begin{align}
 \langle Ph,k\rangle&=-\langle h,Qk\rangle,\qquad
 \langle Qh,k\rangle=-\langle h,Pk\rangle,\label{B:adjoint}\\
 \langle Ph,Pk\rangle&=\langle Qh,Qk\rangle
       =\tfrac14\langle\nabla_2h,\nabla_2k\rangle .\label{B:equal}
\end{align}
The Fourier expansion is orthogonal and complete in the graph
norm as well as in $L^2$. The operator $P$ raises the angular
index by one and $Q$ lowers it by one.
\end{lemma}

\begin{proof}
In the graph closure the last two coordinates are the distributional
derivatives of the first. This follows by testing against compactly
supported smooth functions, since $X$ and $Y$ are divergence free.
Thus projection onto the first coordinate is injective. The closed
linear graph is weakly closed. On the smooth core $[X,Y]=0$, and
integration by parts gives
$\langle Xh,Yk\rangle=\langle Yh,Xk\rangle$. Expanding $P,Q$
proves \eqref{B:adjoint} and \eqref{B:equal} on the core. Continuity
gives the identities on the graph closure. No identification with a
maximal distributional domain is required.

Direct calculation gives
$T_\alpha P=e^{i\alpha}PT_\alpha$ and
$T_\alpha Q=e^{-i\alpha}QT_\alpha$ on the core.
The pair of derivatives is transformed by an orthogonal matrix.
Hence the action is isometric in the graph norm, and it is strongly
continuous by density from the core. These facts extend the
intertwining identities to $\mathcal D_0$. In both Hilbert norms
the circle projections are mutually orthogonal. Convolution in the
circle variable with the Fej\'er kernels tends strongly to the
identity by strong continuity, proving completeness in both norms.
\end{proof}

The identity below is a bilinear form of the cancellation that leaves
two adjacent modes at the lower end of a Fourier tail
\cite[Sections~3--4]{OpenAIWM}. We follow the exposition in
\cite{Polygon}. Fix $\lambda\in\mathbb R$ and set
\[
 D=X-i\lambda,\qquad A_m=-i\Pi_{\ge m+1}Y,\qquad
 \Pi_{\ge m+1}=\sum_{k\ge m+1}\Pi_k .
\]
The sum is a strong operator limit on $L^2$. For every measurable
base region $E$ we have
$\|A_m h\|_{L^2(E)}\le\|Yh\|_{L^2(E)}$, since projection acts
fiberwise. We use the same symbol $E$ for its inverse image in
the frame bundle.

\begin{lemma}\label{B:endpoint}
For $u,z\in\mathcal D_0$ and $m\in\mathbb Z$,
\begin{equation}\label{B:bilinear}
\begin{aligned}
 \tfrac12\sum_{j=m}^{m+1}\langle\nabla_2u_j,\nabla_2z_j\rangle
 ={}&\langle Du,A_mz\rangle+\langle A_mu,Dz\rangle\\
 &+\langle i\lambda u_{m+1},Pz_m\rangle
  +\langle Pu_m,i\lambda z_{m+1}\rangle .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For $j\ge m$ the $(j+1)$-components of $Xu$ and $A_mu$ are
$Pu_j+Qu_{j+2}$ and $Pu_j-Qu_{j+2}$, respectively.
Consequently the contribution to
$\langle Xu,A_mz\rangle+\langle A_mu,Xz\rangle$ is
\[
 2\langle Pu_j,Pz_j\rangle-2\langle Qu_{j+2},Qz_{j+2}\rangle .
\]
Summing and using \eqref{B:equal} leaves precisely the left side of
\eqref{B:bilinear}. Substitute $X=D+i\lambda$. For the terms with $\lambda$, write
\[
 c_j=\langle i\lambda u_{j+1},Pz_j\rangle
        +\langle Pu_j,i\lambda z_{j+1}\rangle .
\]
Their contribution at index $j$ is
\[
 c_j-\langle i\lambda u_{j+1},Qz_{j+2}\rangle
      -\langle Qu_{j+2},i\lambda z_{j+1}\rangle=c_j-c_{j+1}
\]
by \eqref{B:adjoint} and conjugate linearity in the second slot.
Thus the derivative terms telescope with step two, the spectral
terms with step one. Only $c_m$ survives in the second sum. All series used here converge absolutely
by Cauchy--Schwarz and graph Parseval.
\end{proof}

\section{Spatial smoothing and the order of limits}

We use the two smoothing scales of \cite{Hu,Polygon}. The estimates
below are in the base variables, with the frame held fixed in a
flat chart.

Choose $C_0>3$ so large that $c(C_0-2)>4$ in
Lemma~\ref{B:geometry}. Choose $L>2C_0+6$. For $\delta>0$ write
\[
 V_\delta=\{r>C_0\delta\},\qquad
 W_\delta=\{r\ge L\delta\}.
\]
Let $\rho$ be a nonnegative smooth radial kernel of integral one
supported in the Euclidean unit ball, and
$\rho_\delta(y)=\delta^{-d}\rho(y/\delta)$.
For $x\in V_\delta$, use a flat chart parallelizing the frame to set
\[
 S_\delta h(x,v,w)=
 \int_{\mathbb R^d}\rho_\delta(y)\,h(x-y,v,w)\,dy.
\]
Here the chart is the embedded Euclidean ball centered at $x$ and
parallel transport follows the unique short segment. Since
$c(C_0-2)>4$, small variations of $x$ and the translated kernel
supports lie in a common chart. Spatial derivatives may thus be
taken in fixed Euclidean coordinates.
Extend the result by zero off $V_\delta$. Radial symmetry makes the
definition independent of the chart.

\begin{lemma}\label{B:smooth}
For any $h\in L^2(\mathcal V)$ one has
\begin{equation}\label{B:bound}
 \|S_\delta h\|_2\le\|h\|_2,\qquad
 \delta\|\nabla_x S_\delta h\|_{L^2(V_\delta)}
 \le C\|h\|_2.
\end{equation}
For each fixed $h$,
\begin{equation}\label{B:little}
 \|S_\delta h-h\|_2\longrightarrow0,\qquad
 \delta\|\nabla_x S_\delta h\|_{L^2(V_\delta)}
 \longrightarrow0.
\end{equation}
If $g$ is supported in $W_\delta$ and its distributional derivative
$Dg$ lies in $L^2$, then $S_\delta g\in\mathcal D_0$ and
$DS_\delta g=S_\delta Dg$ globally.
\end{lemma}

\begin{proof}
If $y$ is a source point for a center $x\in V_\delta$, then
$r(y)>(C_0-1)\delta$. Thus the reverse short segment also lies
in an embedded flat ball at $y$. Parallel transport in the two
directions is inverse and preserves the fiber probability. The
kernel has row and column integrals at most one. For the gradient
kernel their absolute analogues are at most $C/\delta$ by scaling.
Schur's bound, applied to the fiber $L^2$ norms, proves
\eqref{B:bound}. The gradient is taken only in $V_\delta$.
For a smooth compactly supported input, approximation by the
identity and a uniform bound on the interior derivative prove
\eqref{B:little}. Approximation in $L^2$ and \eqref{B:bound}
give the fixed-input limits.

For $g$ supported in $W_\delta$, both $S_\delta g$ and $S_\delta Dg$
vanish on $\{r<(L-1)\delta\}$, since local differentiation does
not enlarge support. In the interior, convolution commutes with
$D$ by its constant coefficients in the space variable. There
is a collar of vanishing on both sides of the artificial cutoff,
so the same equality holds distributionally everywhere. The
smoothed function is compactly supported over $M_0$ and has all
horizontal first derivatives in $L^2$. To see graph membership,
use a finite smooth partition on its support subordinate to
product charts for base and fiber. In each chart, smooth each
localized piece in base and fiber coordinates, with support kept
inside the chart. Convergence holds for the function and its
base derivatives in $L^2$, by Euclidean mollification with a smooth
positive density locally equivalent to Lebesgue measure. Multiplying
the base derivatives by the bounded frame coefficients recovers
convergence of $X,Y$. Summing the approximations proves the claim.
\end{proof}

\begin{lemma}\label{B:transfer}
For $b\in L^2$ supported in $W_\delta$ and $u\in\mathcal D_0$,
\begin{equation}\label{B:exchange}
 \langle A_mu,S_\delta b\rangle
   =\langle A_m S_\delta u,b\rangle_{W_\delta}.
\end{equation}
The right side is an interior expression. As a functional of $u$
it extends to $L^2$ with norm at most $C\delta^{-1}\|b\|_2$.
\end{lemma}

\begin{proof}
For arbitrary $h\in L^2$, symmetry of the local kernel and reverse
parallel transport give
$\langle h,S_\delta b\rangle=\langle S_\delta h,b\rangle_{W_\delta}$.
Indeed, the $\delta$-ball around any point of the support of $b$
lies in $V_\delta$. This restricted symmetry does not require
self-adjointness of the truncated operator. Apply it to $h=A_mu$.
On $W_\delta$, $Y$ commutes with spatial convolution, and the
angular projection commutes with parallel transport. Initially
one can check this for smooth compactly supported $u$. The
identity extends by graph density and \eqref{B:bound}. Finally,
$\|A_m S_\delta u\|_{L^2(W_\delta)}$ is bounded by the interior
horizontal gradient norm in \eqref{B:bound}. No derivative across
$\partial V_\delta$ is used.
\end{proof}

\begin{proposition}\label{B:critical}
Let $\varepsilon$ run through a sequence decreasing to zero.
Suppose $g_\varepsilon$ is supported in $W_\varepsilon$,
$g_\varepsilon\rightharpoonup u$ weakly in $L^2$, and
\begin{equation}\label{B:small}
 \|g_\varepsilon\|_2\le B,\qquad
 \|Dg_\varepsilon\|_2\le B\varepsilon
\end{equation}
in the distributional sense. Then $Xu=i\lambda u$ distributionally,
every $u_j$ lies in $\mathcal D_0$, and with
$a_j=\|\nabla_2 u_j\|_2$ one has
\begin{equation}\label{B:limit}
 a_m^2+a_{m+1}^2
  =4\operatorname{Re}\langle i\lambda u_{m+1},Pu_m\rangle
 \quad(m\in\mathbb Z).
\end{equation}
\end{proposition}

\begin{proof}
Let $u^\varepsilon=S_\varepsilon g_\varepsilon$. By
Lemma~\ref{B:smooth} these functions belong to $\mathcal D_0$,
and $Du^\varepsilon\to0$ in $L^2$. For a fixed test function,
move $S_\varepsilon$ onto it by the restricted symmetry of
Lemma~\ref{B:transfer} and use \eqref{B:little}. Thus
$u^\varepsilon\rightharpoonup u$ and $Du=0$ distributionally.

\smallskip
\noindent\emph{A bound at a single scale.}
Set $a_j^\varepsilon=\|\nabla_2(u^\varepsilon)_j\|_2$.
Test \eqref{B:bilinear} with both inputs equal to $u^\varepsilon$.
By \eqref{B:bound}, $\|A_m u^\varepsilon\|_2\le CB/\varepsilon$.
By \eqref{B:equal},
$\|P(u^\varepsilon)_m\|_2=a_m^\varepsilon/2$. Hence
\[
 \tfrac12\big((a_m^\varepsilon)^2+(a_{m+1}^\varepsilon)^2\big)
 \le 2CB^2+|\lambda|B a_m^\varepsilon .
\]
This bounds each individual mode in the graph norm. It does not
give a summable majorant over all modes. Extract a diagonal subsequence
on which $(u^\varepsilon)_j\rightharpoonup u_j$ weakly in
$\mathcal D_0$ for every $j$. The weakly closed graph of
Lemma~\ref{B:graph} and uniqueness of the $L^2$ weak limit justify
both membership and identification of the graph limits.

\smallskip
\noindent\emph{Transfer at a fixed coarse radius.}
Put $u^\varepsilon,u^\delta$ in \eqref{B:bilinear}, fixing
$\delta$ from the subsequence and letting $\varepsilon\to0$
first. The term $\langle Du^\varepsilon,A_m u^\delta\rangle$
is $O(B^2\varepsilon/\delta)$. Since $D$ is local,
$Dg_\delta$ is supported in $W_\delta$. The other bulk term is
\begin{align*}
 \langle A_m u^\varepsilon,Du^\delta\rangle
 &=\langle A_m S_\delta u^\varepsilon,Dg_\delta\rangle_{W_\delta}\\
 &\longrightarrow\langle A_m S_\delta u,Dg_\delta\rangle_{W_\delta}
\end{align*}
by \eqref{B:exchange} and its $L^2$ continuity at fixed $\delta$.
Now let $\delta\to0$. The last pairing is bounded by
\[
 B\delta\,\|\nabla_x S_\delta u\|_{L^2(V_\delta)}=o(1)
\]
by \eqref{B:little}, since $u$ is fixed. Each remaining term in
\eqref{B:bilinear} involves only finitely many modes, with one
input fixed at each of the two limits. Graph weak convergence
therefore suffices on each pass. Combining the two conjugate
endpoint terms gives \eqref{B:limit}.
\end{proof}

\section{The angular maximum principle and the orbit average}

\begin{lemma}[The angular maximum principle]\label{B:rigidity}
Under the hypotheses of Proposition~\ref{B:critical}, the sequence
$a_j=\|\nabla_2u_j\|_2$ satisfies
\begin{equation}\label{B:logconvex}
 a_j\le|\lambda|\,\|u_j\|_2,\qquad a_j^2\le a_{j-1}a_{j+1}
 \quad(j\in\mathbb Z).
\end{equation}
Consequently $Xu=Yu=0$ in distributions, and $u=0$ if $\lambda\ne0$.
\end{lemma}

\begin{proof}
Since $4\|Pu_m\|_2^2=a_m^2$, completing the square in
\eqref{B:limit} gives
\begin{equation}\label{B:square}
 a_{m+1}^2+\|2Pu_m-i\lambda u_{m+1}\|_2^2
 =\lambda^2\|u_{m+1}\|_2^2 .
\end{equation}
This proves the first bound and, by Parseval, $a_j\to0$ as
$|j|\to\infty$. To obtain the second, project $Xu=i\lambda u$ onto
mode $m+1$. Testing against smooth compactly supported functions of
that mode gives
\[
 i\lambda u_{m+1}=Pu_m+Qu_{m+2}.
\]
Both terms on the right belong to $L^2$ by
Proposition~\ref{B:critical}. Substitution in \eqref{B:limit} cancels
$a_m^2$ and gives
\[
 a_{m+1}^2=4\operatorname{Re}\langle Qu_{m+2},Pu_m\rangle
       \le a_m a_{m+2}.
\]
In particular $b_j=a_j^2$ is subharmonic on the integer line,
\[
 2b_j\le b_{j-1}+b_{j+1}.
\]
If some $b_j$ were positive, decay at both ends would give a positive
global maximum. Each neighbor of a maximizing index would also maximize
$b$, forcing $b$ to be constant. Thus every $b_j$ vanishes. The
Fourier partial sums have both derivatives zero and converge in $L^2$
to $u$. Passing to distributions gives $Xu=Yu=0$. Now use
$Xu=i\lambda u$.
\end{proof}

\begin{remark}[Summing the squares]\label{B:convexity}
One can instead sum \eqref{B:square} before projecting the transport
equation. Dropping the square proves $\sum_m a_m^2<\infty$. Orthogonality
of the modes in the graph norm now gives convergence of the
Fourier partial sums in $\mathcal D_0$ to their $L^2$ limit $u$.
Summation of \eqref{B:square} is therefore legitimate and yields
\[
 \|Xu\|_2^2+\|Yu\|_2^2+
 \sum_m\|2Pu_m-i\lambda u_{m+1}\|_2^2
 =\lambda^2\|u\|_2^2 .
\]
As $Xu=i\lambda u$, the first term exhausts the right side.
Thus $Yu=0$ and $2Pu_m=i\lambda u_{m+1}$ for every $m$. Taking
the $(m-1)$-component of the equation for $Xu$ gives
$2Qu_m=i\lambda u_{m-1}$. For $\lambda\ne0$, \eqref{B:equal}
implies $\|u_{m+1}\|_2=\|u_{m-1}\|_2$. A two-periodic sequence in $\ell^2(\mathbb Z)$ vanishes identically.
\end{remark}

\begin{proposition}\label{B:field}
If $\mathcal U_tF=e^{i\lambda t}F$ for all $t$ and
$F\in L^2(\mathcal V,\nu)$, then $F=0$ for $\lambda\ne0$.
If $\lambda=0$, then $XF=YF=0$ in distributions. If also $F$
comes from the unit tangent bundle, all its horizontal derivatives
vanish.
\end{proposition}

\begin{proof}
We use the orbit cutoff of \cite[Section~5]{OpenAIE} with the phase
in the time average as in \cite[Section~4]{OpenAIWM}.
Fix $0<s<1$. For all sufficiently small $0<\varepsilon<s$, put
$T=s/\varepsilon$. On the invariant full measure set of complete
regular trajectories
let $G_\varepsilon$ consist of initial frames whose base orbits
satisfy $r>L\varepsilon$ throughout $[0,T]$. This condition is
measurable by continuity along regular orbits. If it fails, some
grid time with spacing $\varepsilon$ has
$r\le(L+1)\varepsilon$. Lemmas~\ref{B:geometry} and \ref{B:flow}
give
\[
 \nu(G_\varepsilon^c)
 \le C_L(2+T/\varepsilon)\varepsilon^2\le C'_L s .
\]
Set $b_\varepsilon=F\mathbf1_{G_\varepsilon}$ and take the
$L^2$ integral
\[
 g_\varepsilon=\frac1T\int_0^T e^{i\lambda t}
                       \mathcal U_{-t}b_\varepsilon\,dt .
\]
Every integrand is supported over $W_\varepsilon$, since its
nonzero part is transported forward along good orbit segments.
The same support property holds for the integral. A difference
quotient of the strongly continuous group gives
\begin{equation}\label{B:averagederiv}
 Dg_\varepsilon
 =\frac{b_\varepsilon-e^{i\lambda T}
          \mathcal U_{-T}b_\varepsilon}{T}.
\end{equation}
Indeed, acting by $e^{-i\lambda h}\mathcal U_h$ shifts the interval
of integration to $[-h,T-h]$. On a smooth compactly supported test
function the generator of $\mathcal U_h$ is $X$, as follows from
the short-time local formula in a compact neighborhood of its
support. Duality therefore identifies \eqref{B:averagederiv} with
the distributional derivative. In particular no derivative of the
indicator of $G_\varepsilon$ was taken.

We have $\|g_\varepsilon\|_2\le\|F\|_2$ and
$\|Dg_\varepsilon\|_2\le 2\varepsilon\|F\|_2/s$. The eigenfunction
equation and unitarity imply
\[
 \|g_\varepsilon-F\|_2\le
 \sup_{\nu(E)\le C'_L s}\|\mathbf1_EF\|_2=:\eta_F(s).
\]
By absolute continuity of the integral of $|F|^2$,
$\eta_F(s)\to0$ as $s\downarrow0$. At fixed $s$ take an $L^2$
weakly convergent subsequence with limit $u_s$.
Proposition~\ref{B:critical} applies, with a constant allowed to
depend on $s$. Weak lower semicontinuity gives
$\|u_s-F\|_2\le\eta_F(s)$. By Lemma~\ref{B:rigidity}, $u_s=0$
for nonzero frequency and $Xu_s=Yu_s=0$ for zero frequency.
Only now send $s\downarrow0$. Strong $L^2$ convergence implies
distributional convergence of the derivatives and proves the
first two claims.

Finally suppose $F=F(x,v)$ is independent of $w$ in flat coordinates.
Rotational symmetry on $v^\perp$ and the trace give
\[
 \mathbb E(w_iw_j\mid v)=\frac{\delta_{ij}-v_iv_j}{d-1}.
\]
Apply this identity to $w_iYF$ by pairing against an arbitrary
smooth compactly supported test in $(x,v)$ and integrating in $w$.
In distributions,
\[
 \partial_{x_i}F=v_i XF+(d-1)\mathbb E(w_iYF\mid x,v)=0.
\]
Independence of $w$ is used only for this final recovery step.
Angular projection need not preserve that independence.
\end{proof}

\section{Point spectrum and weak mixing}

\begin{proposition}\label{B:spectrum}
The physical flow satisfies \eqref{B:specformula}.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{B:field} to $Jf$ from Lemma~\ref{B:lift}.
The nonzero-frequency case follows from isometry. At zero
frequency, on each connected flat ball the lifted function
depends locally only on velocity. Indeed, testing against a
countable dense family of smooth velocity functions gives scalar
functions of position with zero distributional gradient, hence
constants on the ball. By density this gives a single
$L^2(S^{d-1})$ value almost everywhere in the ball.

Within the first sheet, connectedness of $\Omega^\circ$ and a
countable cover by overlapping balls thus give $f(x,v)=a(v)$.
The other sheet has the same physical representative because
$Jf$ is a pullback. In an unfolded chart across $F_i$, the two
open half-balls have representatives $a(v)$ and $a(S_iv)$.
Constancy in the base variable throughout the ball gives $a(S_iv)=a(v)$ in
$L^2(S^{d-1})$. This comparison takes place on sets of positive
volume and does not require boundary traces. The orthogonal
action on $L^2(S^{d-1})$ is strongly continuous by density of
continuous functions. Invariance extends from $H$ to $K$. It is the
pullback from the physical billiard that gives invariance under
\emph{each} reflection. A loop starting inside a sheet of the double
and crossing facets transversely has an even number of crossings.

Conversely, an invariant direction function has a representative
invariant under $H$ on a common conull $H$-stable subset of the
sphere, by countability of $H$. Finite collisions on compact
regular segments imply invariance along the physical flow.
\end{proof}

\begin{proposition}\label{B:weak}
The first three conditions of Theorem~\ref{B:main} are equivalent.
\end{proposition}

\begin{proof}
If $K$ is transitive, averaging continuous functions over $K$
gives their spherical mean. By density the same averaging
projection on $L^2$ has only constants in its image. If $K$ fails
to be transitive, distance to one proper compact orbit gives a
nonconstant continuous invariant function. Now use
Proposition~\ref{B:spectrum}.

For completeness, a nonconstant eigenfunction $f$ produces the
nonconstant invariant kernel $f(x)\overline{f(y)}$ for the
synchronous product. In the other direction assume ergodicity
and suppose the product has a nonconstant invariant $L^2$ kernel.
Subtract its mean. Integrating either coordinate now gives zero
by ergodicity. The corresponding integral operator $A$ is a
nonzero Hilbert--Schmidt operator on the orthogonal complement of
the constants, commuting with all $U_t$ by invariance of the
kernel. A positive eigenvalue of the compact operator $A^*A$
has a nonzero finite-dimensional invariant eigenspace. The
commuting unitaries on it are simultaneously diagonalizable and
strong continuity makes each character of time of the form
$e^{i\lambda t}$. This contradicts \eqref{B:specformula} and
ergodicity.
\end{proof}

\section{The reflection criterion}

\begin{proposition}\label{B:group}
The last three conditions of Theorem~\ref{B:main} are equivalent.
\end{proposition}

\begin{proof}
The facet normals span $\mathbb R^d$, since a vector orthogonal
to all normals would give an entire line in the bounded polytope.
If $\Gamma$ is disconnected, the spans of its components are
mutually orthogonal. The length of the projection of a unit
vector onto any one component is invariant under $K$ and
nonconstant. Conversely, if a proper nonzero subspace $E$ is
invariant, every $n_i$ lies in $E$ or in $E^\perp$. Indeed,
if $u\in E$ has nonzero inner product with $n_i$, then
$u-S_i u$ is a nonzero multiple of $n_i$ in $E$. Otherwise
$n_i\perp E$. Both types must occur by spanning. Hence $\Gamma$
is connected precisely when $K$ is irreducible. A finite group
cannot be transitive on the sphere, so transitivity implies the
fifth condition.

That the fifth condition implies $K=O(d)$ follows from
\cite[Theorem~1]{EatonPerlman}. We detail the argument here.
For a unit vector $a$ write $S_a=I-2aa^{\mathsf T}$, and regard
$O(E)$ as acting trivially on $E^\perp$.

At least one normal has an infinite $H$-orbit. Otherwise the union
of all normal orbits would be a finite spanning set on which $H$
acts faithfully. Choose distinct orbit vectors $a_j$ converging to
$a$. As $S_{g n_i}=g S_i g^{-1}$, all $S_{a_j}$ and their limit
$S_a$ belong to $K$. Passing to a subsequence, write
\[
 a_j=\cos\alpha_j\,a+\sin\alpha_j\,b_j,\qquad
 0<\alpha_j\to0,\qquad b_j\in S^{d-1}\cap a^\perp,\quad b_j\to b.
\]
The product $S_{a_j}S_a$ rotates the plane with ordered basis
$(a,b_j)$ by $2\alpha_j$ and fixes its orthogonal complement.
For any $\beta\in\mathbb R$ choose integers $m_j$ with
$2m_j\alpha_j\to\beta$. Taking the limit of the $m_j$-th powers
shows that $K$ contains all rotations of $\operatorname{span}(a,b)$.
With the reflection $S_a$ it contains the full orthogonal group
of that plane.

Suppose $K$ contains $O(E)$ for $2\le\dim E<d$. By irreducibility
some facet normal $n$ has nonzero components in both $E$ and
$E^\perp$. Write $F=S_n E$ and $V=E+\mathbb R n=E+F$.
Then $K$ contains $O(F)$ and $\dim(E\cap F)=\dim E-1$.
Choose a unit vector $e\in E\cap F$. We claim that
$K_V=K\cap O(V)$ is transitive on the unit sphere of $V$.

Indeed, for a unit $u\in V$ sufficiently close to $e$, write
$u=e+x+y$ with $x\in E$, $y\in F$ and $\|x\|<1/2$.
This is possible by a linear right inverse to the surjection
$E\oplus F\to V$, $(x,y)\mapsto x+y$, applied to $u-e$.
Remove the $e$-component of $x$, adding it to $y$. With
$x\perp e$ now, let
$z=x+\sqrt{1-\|x\|^2}\,e$. Then $z$ is a unit vector in $E$
and $u-z\in F$. Some element of $O(E)$ takes $e$ to $z$.
The vectors $u,z$ have the same orthogonal projection onto
$F^\perp$ and hence equal lengths of their projections onto $F$.
Some element of $O(F)$ therefore takes $z$ to $u$.
This proves that the orbit of $e$ contains a neighborhood of $e$.
It is open by the group action and closed by compactness of $K_V$.
The sphere of $V$ is connected, proving the claim.

Conjugating $S_e$ by $K_V$ gives every reflection with normal in
$V$. These generate $O(V)$, as one can map an orthonormal basis
onto its target one vector at a time by reflecting in the normal
given by the difference of the current and desired vectors whenever
they differ. This increases the dimension by one. Iteration gives
$K=O(d)$, which implies transitivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:main}]
Combine Propositions~\ref{B:spectrum}, \ref{B:weak}
and \ref{B:group}.
\end{proof}

\begin{remark}[Orthogonal products and prisms]\label{B:products}
If $\Gamma$ has components with spans $E_1,\ldots,E_k$, then
$\mathbb R^d=\bigoplus_j E_j$ orthogonally. Each defining
inequality $\langle n_i,x\rangle\le c_i$ depends on only one
component of $x$. Thus $\Omega$ is an orthogonal product of
lower-dimensional polytopes. Conversely such a product has a
disconnected graph. In dimension three a nontrivial product is
a right prism, including the rectangular box. For the product
of an irrational triangle with an interval the reflection group
is infinite, yet the absolute value of the axial velocity is
conserved. This shows why one must check connectivity in addition
to infinitude.
\end{remark}

\begin{remark}[Sphere measure and fixed speed]\label{B:speed}
For a box the group consists of coordinate sign changes, so the
absolute values of the velocity components are conserved. At a
fixed direction unfolding gives oscillatory modes of a torus
flow. Their temporal frequencies vary with the velocity. For
any fixed nonzero wave vector, a specified frequency is attained
only on a set of directions of spherical measure zero. This
agrees with \eqref{B:specformula}. Allowing a distribution of
speeds would introduce speed itself as an additional invariant.
The construction of the two-frame bundle would also fail in
dimension one, where interval billiards are periodic.
\end{remark}

\section{A finite test and the simplex exceptions}\label{B:tests}

A product of two facet reflections can have finite order even when
the group generated by all the reflections is dense. We first show
that orders exceeding five are already decisive in the irreducible
case. The proof takes place in three dimensions.

\begin{lemma}\label{B:poles}
In a finite subgroup of $\mathrm{SO}(3)$ any two rotations of order
at least six have the same axis.
\end{lemma}
\begin{proof}
Suppose the group contains one such rotation and has order $N$.
Partition the poles of all nonidentity rotations on $S^2$ into
orbits, with stabilizer orders $m_1\le\cdots\le m_k$. A nonidentity
rotation fixes two poles. Counting pairs of a rotation and a fixed pole
by orbits gives
\[
 \sum_{i=1}^k \frac{N}{m_i}(m_i-1)=2(N-1).
\]
Since $N\ge6$ and $m_i\ge2$, we have $k=2$ or $3$. If $k=2$, both
stabilizers have order $N$ and every rotation fixes the same pole.
If $k=3$, then $m_3\ge6$ and $\sum_i1/m_i=1+2/N>1$. Hence
$m_1=m_2=2$ and $m_3=N/2$. The last orbit has two points. The square
of any rotation of order at least six is nonidentity and fixes both
points. Its axis is the axis of the original rotation.
\end{proof}

Write $\mathcal R=\{h n_i:h\in H,\ 1\le i\le q\}$ and set
\[
 C_+=\left\{\frac12,\frac1{\sqrt2},\frac{\sqrt5-1}{4},
                      \frac{\sqrt5+1}{4}\right\},\qquad
 C=\{0,1,-1\}\cup C_+\cup(-C_+).
\]
These eleven numbers are the possible cosines of angles in $[0,\pi]$
whose ratios to $\pi$ have reduced denominator at most five.

\begin{proposition}\label{B:test}
Suppose $d\ge3$ and $\Gamma$ is connected. If $H$ is finite, then
$\langle a,b\rangle\in C$ for all $a,b\in\mathcal R$. Conversely,
fix any $d$ linearly independent facet normals. If all inner
products of elements of $\mathcal R$ with these $d$ normals belong
to $C$, then $H$ is finite and $|\mathcal R|\le 11^d$.
\end{proposition}
\begin{proof}
Suppose $H$ is finite. For independent $a,b\in\mathcal R$, put
$E=\operatorname{span}(a,b)$ and $A=S_a S_b\in H$. By irreducibility
some facet normal $n$ has nonzero components both in $E$ and in
$E^\perp$. In the three-space $V=E+\mathbb R n$ the transformations
$A$ and $S_n A S_n$ are rotations of the same order. Their axes
are distinct since their rotation planes $E$ and $S_n E$ differ.
They generate a finite subgroup of $\mathrm{SO}(V)$, so
Lemma~\ref{B:poles} bounds their order by five. The angle of the
product is twice the angle between the normals up to sign. This
proves the asserted restriction. Parallel normals give $\pm1$.

For the converse, the $d$ prescribed inner products determine a vector
uniquely. Thus at most $11^d$ vectors can occur. The action of $H$
on this finite spanning set is faithful.
\end{proof}

With exact comparisons this is a finite decision procedure. Start
with the facet normals. Apply every generating reflection to each
new vector once, retaining each distinct image. An inner product
outside $C$ certifies infinitude. Otherwise the list closes after at
most $11^d$ distinct vectors. Testing only the original pairs would
miss the role of their images under successive reflections.

\begin{proof}[Proof of Corollary~\ref{B:simplex}]
The supporting hyperplanes of any $d$ facets of a simplex meet in
a single vertex. Hence any $d$ facet normals are independent. A
dependence among all $d+1$ normals must use every one. If $\Gamma$
were disconnected, projecting this dependence onto the span of a
component would give a dependence among a proper subset.

Thus failure of weak mixing forces $H$ to be finite. By
Proposition~\ref{B:test}, every entry of the Gram matrix of the
outward unit normals lies in $C$. There are only finitely many such
matrices for fixed $d$. Each determines the ordered normals up to an
orthogonal transformation, since they span $\mathbb R^d$. Translate
the common vertex of the first $d$ facets to the origin. The only
remaining offset, that of the opposite facet, is positive and can
be scaled to one. This proves finiteness up to similarity.

An irrational dihedral angle gives a product of infinite order,
since the angle of the outward normals is supplementary to the
interior dihedral angle. 
For a regular simplex, the distinct outward normals have common
inner product $-1/d$. To see this, center the $d+1$ coordinate
vectors in $\mathbb R^{d+1}$ at their barycenter and normalize in
the hyperplane where the coordinates sum to zero. The normals
are the negatives of these unit vectors. If their angle $\gamma$
were rational relative to $\pi$, then
$2\cos\gamma=e^{i\gamma}+e^{-i\gamma}$ would be an algebraic
integer. The rational number $-2/d$ is not an integer for $d\ge3$.
This contradiction proves the assertion by Theorem~\ref{B:main}.
\end{proof}

\begin{corollary}\label{B:rational}
There exists a tetrahedron with weakly mixing billiard flow for which
every dihedral angle is a rational multiple of $\pi$.
\end{corollary}
\begin{proof}
Kedlaya, Kolpakov, Poonen and Rubinstein \cite[Remark~1.10]{KKPR}
give a tetrahedron with dihedral angles
\[
 \pi(1/7,3/7,1/3,1/3,4/7,4/7).
\]
The angle $\pi/7$ gives a rotation of order seven. Since the graph of
a simplex is connected, Proposition~\ref{B:test} forces $H$ to be
infinite. Apply Theorem~\ref{B:main}.
\end{proof}

\section{A finite gas with a movable piston}\label{B:piston}

The criterion can also decide a question about elastic collisions in
one dimension. Consider the finite mechanical system described in
\cite[pp.~1113--1114]{CLS}. A piston of mass $m>0$ moves freely in
$[0,\ell]$. There are finitely many labelled point particles of unit
mass, with nonempty index sets $I$ on the left and $J$ on the right.
Particles on the same side pass through one another. They reflect at
the fixed outer wall and collide elastically with the piston. We fix
the total kinetic energy $E>0$ and use normalized microcanonical
measure.

\begin{corollary}\label{B:gas}
The flow of this finite system is weakly mixing if and only if
$m\ne1$. The same equivalence holds for ergodicity.
\end{corollary}

\begin{proof}
Let $q$ be the piston position, $y_0=\sqrt m\,q$ and $y_i$ the
particle positions. In these coordinates the kinetic energy is
$|\dot y|^2/2$. The configuration polytope in dimension
$1+|I|+|J|\ge3$ is given by
\[
 0\le y_i\le y_0/\sqrt m\le y_j\le\ell
       \qquad(i\in I,\ j\in J).
\]
It is bounded and has nonempty interior. Each wall and each
particle--piston collision gives a facet, since that equality alone
can be imposed with all other constraints strict. The piston can
reach either end only at a multiple collision.

Up to sign, the unit normals for particle $i\in I\cup J$ are
\[
 e_i,\qquad n_i=\frac{\sqrt m\,e_i-e_0}{\sqrt{1+m}} .
\]
A fixed wall reverses $\dot y_i$. At a collision with the piston,
the component along $e_i+\sqrt m\,e_0$ is preserved by conservation
of momentum. The orthogonal component in their coordinate plane
changes sign by elasticity and separation after collision. Thus the
reflection is $S_{n_i}$. The linear mass scaling sends microcanonical
measure to uniform position times uniform direction on the speed
sphere of radius $\sqrt{2E}$. A constant change of time reduces
the speed to one.

For distinct particle indices we have
\[
 \langle n_i,n_j\rangle=c=\frac{1}{1+m},\qquad
 \langle e_i,n_i\rangle=\sqrt{1-c}.
\]
In particular the normal graph is connected. If the group is finite,
Proposition~\ref{B:test} gives $c,\sqrt{1-c}\in C_+$. The only
possibility is $c=1/2$, as one sees by intersecting
\[
 \{t^2:t\in C_+\}
   =\left\{\frac14,\frac12,\frac{3-\sqrt5}{8},
                          \frac{3+\sqrt5}{8}\right\}
 \quad\text{with}\quad \{1-t:t\in C_+\}.
\]
Hence $m=1$. Conversely, when $m=1$ a collision exchanges the two
velocities and a wall changes a sign. The group is contained in the
finite signed permutation group. Theorem~\ref{B:main} proves both
claims.
\end{proof}

This conclusion holds for each fixed particle count and mass. It
gives no uniform time scale for equilibration as either varies.

\section{An affine proof for nonzero frequencies}
\label{B:alternative}

The direct argument in Lemma~\ref{B:rigidity} already eliminates
all nonzero frequencies. We record another implication that may
be useful if one obtains transverse rigidity by a different
method. Indeed, if $XF=i\lambda F$ and $YF=0$ for a physical
lift, the conditional second moment in Proposition~\ref{B:field}
gives the plane-wave equation $\nabla_xF=i\lambda vF$. Unlike
the linear group in Theorem~\ref{B:main}, the group acting on the
amplitudes below remembers the offsets of the reflecting facets.

\begin{proposition}\label{B:affine}
Let $F=Jf$ be a folded function as in Lemma~\ref{B:lift}.
Suppose that, in every flat chart including those across the
facets, $\nabla_x F=i\lambda vF$ distributionally, where
$\lambda\ne0$. Then $F=0$.
\end{proposition}

\begin{proof}
Multiplication by $e^{-i\lambda x\cdot v}$ gives zero horizontal
gradient. On $\Omega^\circ$ one obtains
$f(x,v)=e^{i\lambda x\cdot v}a(v)$ for some $a\in L^2(S^{d-1})$.
Compare both open halves of a chart unfolded by the affine facet
reflection $g(x)=Rx+b$. In the unfolded coordinates the second
copy has position $Rx+b$ and velocity $Rv$. Constancy of the
wave amplitude across the chart gives
\[
 a(Rv)=e^{-i\lambda b\cdot Rv}a(v).
\]
Composition gives the same equality for every element of the
group generated by the affine facet reflections.

Here composition is justified in $L^2(S^{d-1})$ since orthogonal
maps preserve spherical measure. Indeed, for $g_k=(R_k,b_k)$
the translation in $g_2g_1$ is $R_2 b_1+b_2$, exactly the vector
obtained by combining the two phases.

This affine group has no common fixed point. Otherwise all
supporting hyperplanes would pass through it and the intersection
of the defining half-spaces would be an unbounded cone, since
the polytope has interior. A bounded orbit would have a unique
smallest enclosing ball and its center would be fixed. Existence
of the center follows by minimizing the maximal distance to the
compact orbit closure. Uniqueness follows by the parallelogram
identity at two proposed centers. Thus the orbit of the origin
contains $b_j$ with $|b_j|\to\infty$, corresponding to group
elements $(R_j,b_j)$. Pass to a subsequence $R_j\to R$. The
left sides $a(R_jv)$ converge strongly in $L^2$ to $a(Rv)$.

The right sides converge weakly to zero. In fact, for any test
function the product of $a$ and the conjugate test is an $L^1$
density on the sphere. Its oscillatory integral has frequency
vector $\lambda R_j^{\mathsf T}b_j$ tending to infinity in norm.
To justify the decay, rotate the frequency vectors onto a fixed
axis and extract a convergent subsequence of rotations. The
rotated densities converge in $L^1$ by strong continuity.
For the limiting density the projection onto this axis is
absolutely continuous, since the projection of spherical
probability itself has density $c_d(1-t^2)^{(d-3)/2}$ on
$(-1,1)$. The one-dimensional Riemann--Lebesgue lemma gives
the required decay. Hence $a=0$ and $F=0$.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\end{document}